\documentclass[11pt,letterpaper]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{tikz}
\usepackage[letterpaper,margin=1in,footskip=30pt]{geometry}
\usepackage[hidelinks,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={On the Integrality Gap of TSP on 4-Regular Graphs},pdfauthor={Tianhang Lu}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{observation}[theorem]{Observation}
\newtheorem{property}{Property}
\newcommand{\A}{\mathcal A}
\newcommand{\Sg}{\mathcal S}
\newcommand{\G}{\overline G}
\newcommand{\D}{\overline D}
\newcommand{\ser}{\mathop{\rm SER}\nolimits}
\newcommand{\opt}{\mathop{\rm OPT}\nolimits}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcounter{algorithm}
\newcounter{stepno}
\newenvironment{procedure}[4]{%
  \par\medskip\noindent\begin{minipage}{\linewidth}
  \refstepcounter{algorithm}\label{#1}%
  \hrule height .8pt\vskip 3pt
  \noindent\textbf{Algorithm \thealgorithm}\enspace #2\par
  \vskip 3pt\hrule\vskip 3pt
  \noindent\textbf{Input}\enspace #3\par
  \noindent\textbf{Output}\enspace #4\par
  \begin{list}{\small\arabic{stepno}.}{\usecounter{stepno}%
  \setlength{\leftmargin}{1.9em}\setlength{\labelwidth}{1.35em}%
  \setlength{\labelsep}{.55em}\setlength{\topsep}{2pt}%
  \setlength{\parsep}{0pt}\setlength{\itemsep}{1.5pt}}%
}{\end{list}\vskip 2pt\hrule height .8pt\end{minipage}\par\medskip}
\title{\vspace{-1em}On the Integrality Gap of TSP on 4-Regular Graphs}
\author{Tianhang Lu\\[2pt]
  \small School of Mathematical Sciences, Ocean University of China, Qingdao, China\\
  \small E-mail: \href{mailto:lutianhang@stu.ouc.edu.cn}{lutianhang@stu.ouc.edu.cn}}
\date{}
\begin{document}
\maketitle
\vspace{-2.6em}
\begin{abstract}
We prove that the subtour elimination relaxation (SER) for the traveling salesman problem has an integrality gap of at most $4/3$ on the shortest path metrics of connected simple 4-regular graphs.
For such a graph $G$ with $n$ vertices and $a$ cut vertices, we show that $\ser(G)\geq n+a$ and construct a tour of cost at most $4n/3+a-1$ in deterministic polynomial time.
We adapt the matching construction of Gupta, Sohrabi and Tun\c{c}el for 3-connected graphs.
Our depth-first search gives priority to edges in two-edge cuts and uses four-edge cuts to guide the search within disjoint vertex sets.
By reducing the cost of a fractional matching in all these sets simultaneously, we offset the extra cost imposed by two-edge cuts.
\end{abstract}

\section{Introduction}

In the metric traveling salesman problem (TSP), we are given pairwise distances on $n$ vertices and seek a Hamiltonian cycle of minimum cost.
In the graph-TSP, the distance between two vertices is the length of a shortest path in a connected, undirected, unweighted graph $G=(V,E)$.
Equivalently, we seek a shortest closed walk in $G$ that visits every vertex.

Christofides~\cite{Chr} and Serdyukov~\cite{Ser} independently obtained a $3/2$-approximation for the metric TSP.
Their algorithm augments a minimum spanning tree with a minimum-weight perfect matching on its odd-degree vertices.
Wolsey~\cite{Wol} showed that the cost of the resulting tour is at most $3/2$ times the value of the subtour elimination relaxation (SER).
For the graph-TSP, Oveis Gharan, Saberi and Singh~\cite{OGSS} improved on $3/2$ by sampling a spanning tree from a maximum-entropy distribution.
Karlin, Klein and Oveis Gharan~\cite{KKO} later obtained a ratio of $3/2-\epsilon$ for general metrics, where $\epsilon>0$ is an absolute constant.
They subsequently showed that the integrality gap of SER is also strictly below $3/2$~\cite{KKOgap}.
The gap is conjectured to be at most $4/3$ for every metric~\cite[Conjecture~1]{Goe}.

We prove this conjecture for the shortest path metrics of connected simple 4-regular graphs.
Earlier $4/3$ bounds relative to SER required 3-connectivity or 4-edge-connectivity (Table~\ref{bounds}).
Our deterministic polynomial-time algorithm achieves the same bound assuming only connectivity.

\subsection{Related Work}

For the graph-TSP, M\"omke and Svensson~\cite{MS} combined depth-first search with a circulation to achieve a ratio of $1.461$.
Mucha~\cite{Mucha} refined their analysis to obtain $13/9$, and Seb\H{o} and Vygen~\cite{SV} achieved $7/5$ using ear decompositions.
Gupta, Sohrabi and Tun\c{c}el~\cite[Theorem~2.2]{GST} included reconnection costs in a $b$-matching objective to obtain a tour of cost at most $(89/64)\ser(G)$.

Buhai, Steurer and Svensson~\cite[Theorem~11.1]{BSS} gave a deterministic polynomial-time $(4/3-\varepsilon)$-approximation for all connected graphs, where $\varepsilon>0$ is an absolute constant.
This improves on our approximation ratio and applies to a wider class of graphs.
The guarantee is relative to the optimal tour cost $\opt(G)$, so it does not imply our bound on the integrality gap of SER.

For connected $d$-regular graphs, Feige, Ravi and Singh~\cite{FRS} gave an algorithm whose approximation ratio $1+O(1/\sqrt d)$ tends to one as $d$ grows.
For $d=3$, there is a simple connection between perfect matchings and cycle covers.
Deleting a perfect matching from a cubic graph leaves every vertex with degree two, so the remaining edges form disjoint cycles covering all vertices.
Boyd, Sitters, van der Ster and Stougie~\cite[Theorem~2]{Boyd} used this observation to obtain a $4/3$-approximation for simple bridgeless cubic graphs.
They started with a convex combination of perfect matchings and joined short cycles in the corresponding cycle covers.
M\"omke and Svensson~\cite{MS} and Boyd et al.~\cite[Section~3]{Boyd} obtained the same ratio for bridgeless subcubic graphs, where the degree of each vertex is at most three.
In this setting, Boyd et al.\ used a single minimum-weight perfect matching to decide which edges to delete and which to double.

Subsequent work on cubic graphs improved the ratio and relaxed the connectivity assumptions.
Correa, Larr\'e and Soto~\cite{CLS} obtained a ratio strictly below $4/3$ for 2-connected cubic graphs.
Dun\'{\i}k and Luko\v{t}ka~\cite{DL} achieved $13/10$ for simple bridgeless cubic graphs, and Dvo\v{r}\'ak, Kr\'al' and Mohar~\cite{DKM} obtained $9/7$ for cubic graphs even in the presence of bridges.
By proving a conjecture of Dvo\v{r}\'ak, Kr\'al' and Mohar on 2-connected subcubic graphs, Wigal, Yoo and Yu~\cite[Theorem~1.1]{WYY} obtained a $5/4$-approximation for simple cubic graphs.

For graphs of maximum degree at most four, also called subquartic graphs, Newman~\cite{Newman} obtained a $25/18$-approximation.
She used an optimal solution of the graph subtour relaxation to guide the depth-first search in the algorithm of M\"omke and Svensson.
When the graph is 4-regular and 4-edge-connected, her analysis gives a ratio of $4/3$~\cite[Theorem~1]{Newman}.
Using $b$-matchings, Gupta, Sohrabi and Tun\c{c}el~\cite{GST} obtained $4/3$ for 3-connected simple 4-regular graphs and $13/10$ for 4-connected ones.

Table~\ref{bounds} summarizes the guarantees for simple 4-regular graphs.
Both 4-edge-connectivity in Newman's analysis and 3-connectivity in the matching approach exclude cuts of size two.
We use these cuts to guide the depth-first search in the matching construction of Gupta, Sohrabi and Tun\c{c}el.
This gives a tour of cost at most $(4/3)\ser(G)$ for every connected simple 4-regular graph.

\begin{table}[!htb]
\centering
\small
\renewcommand{\arraystretch}{1.23}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lcl@{}}
\hline
Assumption on $G$ & Upper bound on tour cost & Reference\\
\hline
4-connected & $(13/10)\ser(G)$ & \cite[Theorem~2.3(i)]{GST}\\
3-connected & $(4/3)\ser(G)$ & \cite[Theorem~2.3(ii)]{GST}\\
4-edge-connected & $(4/3)\ser(G)$ & \cite[Theorem~1]{Newman}\\
\hline
Connected & $(4/3-\varepsilon)\opt(G)$ & \cite[Theorem~11.1]{BSS}\\
Connected & $(4/3)\ser(G)$ & Proof of Theorem~\ref{main}\\
\hline
\end{tabular*}
\caption{Tour cost bounds for the graph-TSP on simple 4-regular graphs.}\label{bounds}
\end{table}

\subsection{Our Results and Techniques}\label{overview}

\begin{theorem}\label{main}
For connected simple 4-regular graphs, the integrality gap of SER is at most $4/3$.
\end{theorem}

Given such a graph $G$, we construct a tour of cost at most $(4/3)\ser(G)$ in deterministic polynomial time.
Each cut vertex belongs to two blocks.
Counting it once in each block gives the lower bound $\ser(G)\geq n+a$, where $n$ is the number of vertices and $a$ the number of cut vertices.
To construct a tour of cost at most $4n/3+a-1$, we modify the depth-first search in the matching approach of Gupta, Sohrabi and Tun\c{c}el~\cite{GST}.
As in their algorithm, we use a matching to find a spanning subgraph with all degrees even and then double suitable tree edges to connect its components and obtain an Euler tour.
A two-edge cut, which their 3-connectivity assumption rules out, requires the subgraph to contain both edges or neither.
Our main observation is that the very cuts that restrict our choice of subgraph also tell us where we can avoid repeated traversals.
We therefore give priority to edges in two-edge cuts and, within the regions separated by these cuts, use four-edge cuts to guide the search.
We show that a single search tree suffices to realize the savings in all these regions at once, offsetting the extra cost imposed by two-edge cuts.

\paragraph*{Organization.}
In Section~\ref{notation} we derive a lower bound on SER by summing over blocks.
Section~\ref{construction} gives the algorithm and reduces the proof of Theorem~\ref{main} to two questions.
How short a walk can we find for a given search tree, and how should we choose the tree?
In Section~\ref{analysis} we minimize the cost for a fixed tree by perfect matching and bound the minimum.
In Section~\ref{ideas} we use this bound to choose the tree.
We conclude in Section~\ref{conclusion}.

\paragraph*{Conventions and notation.}
Let $G=(V,E)$ be a connected simple graph on $n\geq3$ vertices.
We denote by $\widehat E$ the edge set of the complete graph on $V$ and by $d_{uv}$ the distance from $u$ to $v$ in $G$.
We write $G[U]$ for the subgraph induced by $U\subseteq V$ and $G-U$ for $G[V\setminus U]$.
The boundary $\delta_G(U)$ consists of the edges with exactly one end in $U$ and is a cut if $\emptyset\ne U\subsetneq V$.
In particular, $\delta_G(V)=\emptyset$.
We omit the subscript when clear, write $\delta(v)$ for $\delta(\{v\})$, and use $\widehat\delta$ for cuts in the complete graph.
For an edge vector $x$ we write $x(F)=\sum_{e\in F}x_e$.

\section{Preliminaries}\label{notation}

To explain how we construct a tour and prove the $4/3$ guarantee, we first introduce the Eulerian formulation of the graph-TSP and the subtour elimination relaxation.
We then recall the properties of depth-first search needed within each block.

\subsection{Graph-TSP and the Subtour Elimination Relaxation}\label{ser-sec}

We represent a closed walk visiting every vertex by a \emph{spanning Eulerian multi-subgraph} of $G$.
This is a connected multigraph on $V$ with even degrees whose edges are copies of edges of $G$.
Its cost is the number of edges counted with multiplicity.
Replacing the edges of a tour in the metric completion by shortest paths gives such a multigraph of equal cost.
Conversely, visiting vertices in order of first occurrence on an Euler tour gives a metric tour of no greater cost by the triangle inequality.

The subtour elimination relaxation of Dantzig, Fulkerson and Johnson~\cite{DFJ}, whose value is the Held--Karp bound~\cite{HK}, is given by
$$\begin{aligned}\ser(G)=\min\quad &\sum_{uv\in\widehat E}d_{uv}x_{uv}\\
\text{subject to}\quad &x(\widehat\delta(U))\geq2 &&\emptyset\ne U\subsetneq V,\\
&x(\widehat\delta(v))=2 &&v\in V,\\
&x_e\geq0 &&e\in\widehat E.\end{aligned}$$
For a graph metric we can also impose the cut constraints directly on $G$~\cite{CFN}.
We write
\begin{equation}\label{lp}
z(G)=\min\{x(E):x(\delta(U))\geq 2,\ \emptyset\ne U\subsetneq V,\ x\geq 0\}.
\end{equation}
Let $\opt(G)$ denote the minimum length of a tour in the metric completion of $G$.
Then
$$n\leq z(G)\leq\ser(G)\leq\opt(G).$$
Indeed, summing the singleton constraints in~(\ref{lp}) gives $2x(E)\geq2n$.
To see that $z(G)\leq\ser(G)$, we route each value $x_{uv}$ of a feasible SER solution along a shortest $u,v$-path in $G$.
The total edge load is $\sum_{uv\in\widehat E}d_{uv}x_{uv}$.
For each cut $\delta_G(U)$, the load across the cut is at least $x(\widehat\delta(U))$, since each path between opposite sides crosses the cut at least once.
Thus the loads are feasible for~(\ref{lp}) and have the same cost as $x$.
In fact, $z(G)=\ser(G)$ by the parsimonious property of Goemans and Bertsimas~\cite{GB}.
Finally, $\ser(G)\leq\opt(G)$ because every tour is feasible for SER.

\subsection{Blocks and Cut Vertices}\label{blocks}

Suppose $G$ is 4-regular with $a$ cut vertices and \emph{blocks} $B_1,\ldots,B_b$, where a block is a maximal 2-connected subgraph of $G$.
Since $G$ is Eulerian, every edge lies in a unique block.
Each cut vertex belongs to at least two blocks and has degree at least 2 in each.
Thus each cut vertex has degree 2 in exactly two blocks, and every other vertex has degree 4 in a single block.
Counting the edges of the block-cut tree at the cut vertices gives $a+b-1=2a$.
Writing $n_i=|V(B_i)|$ and $d_i$ for the number of vertices of degree 2 in $B_i$, we obtain
\begin{equation}\label{occurrences}
b=a+1,\qquad \sum_{i=1}^b n_i=n+a,\qquad \sum_{i=1}^b d_i=2a.
\end{equation}

\begin{lemma}\label{lower}
Let $G$ be a connected simple 4-regular graph on $n$ vertices with $a$ cut vertices.
Every feasible solution $x$ of~(\ref{lp}) satisfies $x(E)\geq n+a$.
\end{lemma}

\begin{proof}
Fix a block $B_i$.
For $v\in V(B_i)$, let $U_v$ be the vertex set of the component containing $v$ after we delete the edges of $B_i$ from $G$.
If $U_v$ contained another vertex of $B_i$, a shortest path in this component from $v$ to $V(B_i)\setminus\{v\}$ would meet $B_i$ only at its ends.
Adding this path to $B_i$ would preserve 2-connectivity, contradicting maximality.
Thus $\delta_G(U_v)=\delta_{B_i}(v)$, so~(\ref{lp}) gives $x(\delta_{B_i}(v))\geq 2$.
Summing over the vertices of each block and using~(\ref{occurrences}), we obtain
\begin{equation*}
2x(E)=\sum_{i=1}^b\sum_{v\in V(B_i)} x(\delta_{B_i}(v))
\geq 2\sum_{i=1}^b n_i=2(n+a).\qedhere
\end{equation*}
\end{proof}

Lemma~\ref{lower} states that each cut vertex adds one unit to the lower bound $n$ on $z(G)$.
We use the stronger bound $n+a$ to account for the cost of visiting each cut vertex in both of its blocks.

\subsection{Depth-First Search Trees}\label{dfs}

Let $T$ be a depth-first search tree rooted at $r$ in a connected undirected graph $G$, and write $T_v$ for the vertex set of the subtree rooted at $v$.
If the search visits $u$ before its neighbor $v$, it reaches $v$ before it finishes exploring $T_u$, so $u$ is an ancestor of $v$.
Consequently, no edge joins distinct child subtrees of a vertex.
If $G$ is 2-connected, the root has only one child, since otherwise $G-\{r\}$ would be disconnected.

We direct tree edges away from $r$ and nontree edges, called \emph{back edges}, from descendant to ancestor.
The \emph{fundamental cycle} of a back edge $b$ consists of $b$ and the tree path between its ends.
If $b$ ends at $u$, let $t_b$ be the unique tree edge of this cycle incident with $u$.
When constructing $T$, our algorithm gives priority to \emph{special edges}, namely those belonging to a cut of size two (a \emph{2-cut}) in the graph being searched.

\section{Our Approach}\label{construction}

To bound the tour cost in terms of SER, we apply the matching approach of Gupta, Sohrabi and Tun\c{c}el~\cite{GST} to the blocks of the graph.
In each noncycle block, we first construct a depth-first search tree $T$ and then use a matching to select a set $J$ of edges to traverse once.
The resulting subgraph has even degree at every vertex, so we obtain a spanning Eulerian multigraph by doubling suitable edges of $T$ to connect its components.

To decide how to construct $T$, we first ask how short a walk we can obtain for a given tree.
For a fixed $T$, each choice of $J$ determines which tree edges we double.
Since choosing fewer edges for $J$ may require doubling more tree edges, we use a minimum-weight perfect matching to find a feasible $J$ that minimizes the total number of traversals.
Our upper bound on this minimum shows how the search order affects both the extra cost imposed by 2-cuts and the savings from traversing certain tree edges only once.
We then choose $T$ so that these savings offset the extra cost.

In Section~\ref{once} we construct a closed walk through all vertices of a block and express its length in terms of $T$ and $J$.
In Section~\ref{choice} we state the bound we need on this length and give sufficient conditions on $T$ and $J$ to ensure it.
Finally, in Section~\ref{app:main} we present the algorithm and combine the bounds for the individual blocks to prove Theorem~\ref{main}.

\subsection{From a Search Tree and an Even Edge Set to a Walk}\label{once}

Let $G=(V,E)$ be a simple 2-connected graph on $n$ vertices, of which $n_2$ have degree 2 and the rest have degree 4.
If $G$ is a cycle, we traverse it once.
Otherwise fix a depth-first search tree $T$ rooted at a vertex $r$ of degree 4.

For each tree edge $uv$ from a vertex $u$ to a child $v$, we form the \emph{group}
$$S(u,v)=\{uw\in E:w\in T_v\}.$$
Each back edge $b$ belongs to the group of $t_b$, so the $n-1$ groups form a partition $\Sg$ of $E$.
Any choice of one edge from each group gives a spanning tree (see also~\cite[Lemma~3.1]{GST}).
This follows by induction from the leaves, since the edge chosen from $S(u,v)$ joins $u$ to the tree already formed on $T_v$.

Let $J\subseteq E$ be \emph{even}, meaning that every vertex has even degree in $(V,J)$, possibly zero.
We form $H_T(J)$ by taking each edge of $J$ once and adding two copies of $uv$ whenever $J$ misses $S(u,v)$.
This preserves even degrees and ensures that every group is represented, so $H_T(J)$ admits an Euler tour visiting every vertex.
Its length is
\begin{equation}\label{jcost}
\operatorname{cost}_T(J)=|E(H_T(J))|=|J|+2|\{S\in\Sg:J\cap S=\emptyset\}|.
\end{equation}

For the matching algorithm of Section~\ref{integer-reduction}, we restrict $J$ to the family $\mathcal J_T$ of even sets that meet every group of size at least three.
Since $E\in\mathcal J_T$, the following minimum is well defined.
\begin{equation}\label{fixed-opt}
f(T)=\min_{J\in\mathcal J_T}\operatorname{cost}_T(J).
\end{equation}

\subsection{Sufficient Conditions for the Tour Cost Bound}\label{choice}

In each noncycle block we seek a depth-first search tree $T$ rooted at a vertex of degree 4 and an even set $J$ meeting every group of size at least three.
As we show in Section~\ref{app:main}, the bound in Theorem~\ref{main} follows if each noncycle block satisfies
\begin{equation}\label{target}
\operatorname{cost}_T(J)\leq\frac{4n+n_2-3}{3}.
\end{equation}
For a given $T$ we minimize~(\ref{jcost}) over $\mathcal J_T$, so it remains to choose $T$ for which $f(T)$ meets this bound.

To bound $f(T)$, we compare it with the expected cost of a random $J\in\mathcal J_T$.
Each 2-cut restricts our choice of $J$, since we must take both edges or neither.
Let $Q$ count the special back edges in groups of size at least three, omitting one special back edge ending at $r$ if there is one.
We show in Section~\ref{analysis} that these restrictions add $Q/3$ to our initial estimate of $(4n-2)/3$.

To offset this increase, we look for tree edges that we can traverse once in every walk in the distribution.
Let $E_1$ consist of the tree edges in singleton groups.
If $M\subseteq E_1$ has the following property, we can save $1/3$ per edge of $M$ by including all of $M$ in $J$.

\begin{property}\label{suff}
For every cut $C$ of $G$ meeting $M$, the set $C\setminus M$ contains three edges no two of which form a group of size two.
\end{property}

\begin{samepage}
\begin{theorem}\label{fixed}
Let $G$ be a simple 2-connected graph with degrees in $\{2,4\}$ and $T$ a depth-first search tree rooted at a vertex $r$ of degree 4.
Given $G$ and $T$, one can find a minimizer $J^*$ in~(\ref{fixed-opt}) in polynomial time by a single minimum-weight perfect matching computation.
For every $M\subseteq E_1$ satisfying Property~\ref{suff},
\begin{equation}\label{balance}
f(T)\leq\frac{4n-2}{3}+\frac{Q-|M|}{3}.
\end{equation}
\end{theorem}
\end{samepage}

By~(\ref{balance}), we obtain~(\ref{target}) if $T$ admits a set $M$ satisfying Property~\ref{suff} with $|M|\geq Q+1-n_2$.
We bound $Q$ and $|M|$ in terms of the same family of vertex sets.
Call the side of a 2-cut that excludes $r$ a \emph{shore}.
Let $\A$ consist of the inclusion-minimal sets among $V$ and all shores, and put $L=|\A|$.

\begin{theorem}\label{structure}
Let $G$ be a simple 2-connected graph with degrees in $\{2,4\}$ and let $r$ be any vertex of degree 4.
In polynomial time we can construct a depth-first search tree $T$ rooted at $r$ and a set $M\subseteq E_1$ satisfying Property~\ref{suff} such that
$$Q\leq L-1\qquad\text{and}\qquad |M|=L-n_2.$$
\end{theorem}

We prove Theorems~\ref{fixed} and~\ref{structure} in Sections~\ref{analysis} and~\ref{ideas}, respectively.

\subsection{The Algorithm and Its Analysis}\label{app:main}

Algorithm~\ref{alg:graph} constructs the tour used to prove Theorem~\ref{main}.
In each noncycle block, we first construct a depth-first search tree $T$ as in Theorem~\ref{structure}.
We then apply Theorem~\ref{fixed} to find a minimizer $J^*$ in~(\ref{fixed-opt}), without requiring $J^*$ to contain the set $M$ used to bound $f(T)$.
The union of the multigraphs $H_T(J^*)$ and the cycle blocks is a spanning Eulerian multigraph.
We shortcut an Euler tour of this union by keeping only the first visit to each vertex.
Throughout the algorithm, we break ties according to fixed orders on the vertices and edges.

\begin{procedure}{alg:graph}{The graph-TSP on 4-regular graphs}
{A connected simple 4-regular graph $G_0$.}
{A tour in the metric completion of $G_0$.}
\item Find the blocks of $G_0$ and initialize $H_0$ to the empty spanning graph.
\item \textbf{For each} block $G$ do the following.
\item \quad If $G$ is a cycle, add its edges to $H_0$ and continue to the next block.
\item \quad Choose a root $r$ of degree 4.
  Mark the special edges and form the family $\A$ of Section~\ref{choice}.
\item \quad Run depth-first search from $r$, giving priority to special edges.
  At the first visit to each nonsingleton $A\in\A$, apply Algorithm~\ref{alg:order}.
\item \quad Use Lemma~\ref{integer-match} to find a minimizer $J^*$ for the resulting tree $T$ and add $H_T(J^*)$ to $H_0$.
\item Traverse an Euler tour of $H_0$ and \textbf{return} the cycle visiting the vertices in the order of their first occurrence.
\end{procedure}

We first bound the number of edge copies contributed by each block.

\begin{corollary}\label{block}
Let $G$ be a simple 2-connected graph on $n$ vertices, of which $n_2$ have degree 2 and the rest have degree 4.
Steps~3--6 of Algorithm~\ref{alg:graph} produce a spanning Eulerian multi-subgraph $H$ of $G$ with at most $(4n+n_2-3)/3$ edges.
\end{corollary}

\begin{proof}
If $G$ is a cycle, the algorithm traverses it once, so $n_2=n$ and $|E(H)|=n\leq(5n-3)/3$ since $n\geq3$.
Otherwise, by Theorem~\ref{structure}, the search tree $T$ admits a set $M$ satisfying Property~\ref{suff} and $Q-|M|\leq n_2-1$.
Applying Theorem~\ref{fixed} to this tree gives
\begin{equation*}
|E(H)|=f(T)\leq\frac{4n-2}{3}+\frac{Q-|M|}{3}
\leq\frac{4n-2}{3}+\frac{n_2-1}{3}=\frac{4n+n_2-3}{3}.\qedhere
\end{equation*}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Let $G_0$ have $n$ vertices and $a$ cut vertices.
The multigraphs of Corollary~\ref{block} span their blocks and meet at the cut vertices.
Their union $H_0$ is therefore connected and spanning, and every degree in $H_0$ is a sum of even degrees.
Summing the block bounds and substituting~(\ref{occurrences}), we obtain
\begin{equation}\label{union}
|E(H_0)|\leq\sum_{i=1}^b\frac{4n_i+d_i-3}{3}
=\frac{4(n+a)+2a-3(a+1)}{3}
=\frac{4n}{3}+a-1.
\end{equation}
Shortcutting an Euler tour of $H_0$ gives a tour $W$ of cost $d(W)\leq |E(H_0)|$.
By Lemma~\ref{lower} and Section~\ref{ser-sec}, $n+a\leq z(G_0)\leq\ser(G_0)\leq\opt(G_0)$.
Combining this with~(\ref{union}) gives
$$\frac{\opt(G_0)}{\ser(G_0)}
\leq\frac{d(W)}{\ser(G_0)}
\leq\frac{4n/3+a-1}{n+a}
=\frac43-\frac{a+3}{3(n+a)}
<\frac43.$$
Since this holds for every connected simple 4-regular graph $G_0$, the integrality gap of SER on this class of metrics is at most $4/3$.

There are $a+1$ blocks.
By Theorems~\ref{structure} and~\ref{fixed}, each noncycle block requires one polynomial-time tree construction and one minimum-weight perfect matching computation.
The algorithm is therefore deterministic and runs in polynomial time.
\end{proof}

\section{Optimizing the Walk}\label{analysis}

For a fixed depth-first search tree $T$, our goal is to find a set $J^*\in\mathcal J_T$ that minimizes the length of the walk and to prove the upper bound on $f(T)=\operatorname{cost}_T(J^*)$ stated in Theorem~\ref{fixed}.

In Section~\ref{integer-reduction} we reduce the problem of finding $J^*$ to a single minimum-weight perfect matching computation.
In Section~\ref{fractional-bound} we give conditions under which the cost of a fractional solution is a weighted average of $\operatorname{cost}_T(J)$ over $J\in\mathcal J_T$ and hence bounds $f(T)$ from above.
Finally, in Section~\ref{initial-section} we construct such a solution and derive~(\ref{balance}).

\subsection{Minimizing the Number of Traversals by Perfect Matching}\label{integer-reduction}

We first express the requirement that $J$ meet every group of size at least three as a condition on degrees.
A group $S(u,v)$ of size at least two is a \emph{star} with \emph{center} $u$.
We call stars of size two and three \emph{pairs} and \emph{triples}, respectively.
The root $r$ has only one child, so its four incident edges form a single group, the \emph{root group}.
A nonroot vertex has at most three incident edges besides its parent edge, so it centers at most one star.
At a triple center only the parent edge lies outside the triple.
Hence an even set $J$ belongs to $\mathcal J_T$ if and only if it has degree at least two at the root and at every triple center.

For $J\in\mathcal J_T$, a singleton or pair $S$ contributes one traversal to $H_T(J)$ if $|J\cap S|=1$ and two otherwise.
To record this saving for a pair $S$, we split its center $u$ as in Figure~\ref{splitfig}.
We move both edges of $S$ from $u$ to a new vertex $u_S$ and add the \emph{connecting edge} $c_S=uu_S$, retaining the names of the original edges.
The two edges of $S$ and the parent edge at $u$ are distinct, so $\deg_G(u)=4$.
In the resulting graph $\G$, both $u$ and $u_S$ are incident with two original edges and $c_S$.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[
  x=1cm,y=.9cm,every node/.style={font=\small},
  unchanged/.style={draw=black!55,line width=.55pt},
  pairedge/.style={line width=.85pt},
  point/.style={circle,fill=black,inner sep=0pt,minimum size=3.6pt}]
% The two panels use the same angles and the same vertical scale.
\coordinate (u) at (0,0);
\coordinate (a) at (-1.5,1);
\coordinate (b) at (-1.5,-1);
\coordinate (v) at (1.5,1);
\coordinate (w) at (1.5,-1);
\draw[unchanged] (a)--(u)--(b);
\draw[pairedge] (u)--node[pos=.53,above=3pt,xshift=-2pt] {$uv$} (v);
\draw[pairedge] (u)--node[pos=.53,below=3pt,xshift=-2pt] {$uw$} (w);
\foreach \p/\side in {a/left,b/left,v/right,w/right}
  \node[point,label=\side:$\p$] at (\p) {};
\node[point] at (u) {};
\node[left=8.5pt] at (u) {$u$};

\draw[->,>=stealth,line width=.65pt] (2.08,0)--(3.32,0);

\begin{scope}[shift={(5.4,0)}]
\coordinate (u) at (0,0);
\coordinate (s) at (1.8,0);
\coordinate (a) at (-1.5,1);
\coordinate (b) at (-1.5,-1);
\coordinate (v) at (3.3,1);
\coordinate (w) at (3.3,-1);
\draw[unchanged] (a)--(u)--(b);
\draw[pairedge] (u)--node[above=1pt] {$c_S$} node[below=1pt] {$-1$} (s);
\draw[pairedge] (s)--node[pos=.53,above=1.5pt] {$0$} (v);
\draw[pairedge] (s)--node[pos=.53,below=1.5pt] {$0$} (w);
\foreach \p/\side in {a/left,b/left,v/right,w/right}
  \node[point,label=\side:$\p$] at (\p) {};
\node[point] at (u) {};
\node[point] at (s) {};
\node[left=8.5pt] at (u) {$u$};
\node[right=8.5pt] at (s) {$u_S$};
\end{scope}
\end{tikzpicture}
\caption{The pair $S=\{uv,uw\}$ before and after splitting its center $u$.}\label{splitfig}
\end{figure}

Given $J\subseteq E$, we extend it to an edge set $K$ in $\G$ by requiring even degree at each new vertex $u_S$.
Since the only edges at $u_S$ are those of $S$ and $c_S$, we must include $c_S$ exactly when $|J\cap S|=1$.
The sum $\deg_K(u)+\deg_K(u_S)$ is then either $\deg_J(u)$ or $\deg_J(u)+2$, so $K$ is even if and only if $J$ is even.
We call an even set $K$ in $\G$ \emph{admissible} if it has degree at least two at the root and at every triple center.
Since none of these vertices is split, this unique extension gives a bijection between $\mathcal J_T$ and the admissible sets.
To recover $J$, we contract the connecting edges and keep the selected original edges.

\begin{table}[htb]
\centering
\small
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{ccc}
\hline
$|J\cap S|$ & $c_S\in K$ & Contribution of $S$ to $|E(H_T(J))|$\\
\hline
$0$ & No & $2$\\
$1$ & Yes & $1$\\
$2$ & No & $2$\\
\hline
\end{tabular}
\caption{Number of traversals contributed by a pair $S$.}\label{paircost}
\end{table}

For $J\in\mathcal J_T$ and its extension $K$, a pair $S$ contributes $2-\mathbf1_{\{c_S\in K\}}$ traversals, where $\mathbf1$ denotes the indicator (Table~\ref{paircost}).
Let $E_1$, $E_2$ and $E_3$ denote the sets of singleton edges, connecting edges and edges in triples or the root group, respectively.
Starting with two traversals for each singleton and each pair, we subtract one for each edge of $K$ in $E_1\cup E_2$.
Since $J$ meets every triple and the root group, we add one for each edge of $K$ in $E_3$.
We therefore assign the weights
\begin{equation}\label{weights}
c_e=\begin{cases} -1& e\in E_1\cup E_2,\\
1& e\in E_3,\\
0& \text{otherwise}. \end{cases}
\end{equation}
Summing over the groups gives
\begin{equation}\label{cost}
\operatorname{cost}_T(J)=C_T+c(K),\qquad
C_T=2(|E_1|+|E_2|),\qquad c(K)=\sum_{e\in K}c_e.
\end{equation}

Since $C_T$ is fixed, it suffices to minimize $c(K)$ over the admissible sets.
Edmonds and Johnson~\cite{EJ} used matching to correct degree parity in the Chinese postman problem.
Following Gupta, Sohrabi and Tun\c{c}el~\cite[Sections~3 and~4]{GST}, we also impose degree restrictions to account for the cost of reconnecting components.

\begin{lemma}\label{integer-match}
A minimum-weight admissible set $K^*$ can be found by one minimum-weight perfect matching computation in a graph with $O(n)$ vertices and edges.
Its associated set $J^*$ minimizes $\operatorname{cost}_T(J)$ over $J\in\mathcal J_T$.
\end{lemma}

\begin{proof}
We add one zero-weight loop at the root and at each triple center, and two at every other vertex of $\G$.
Counting each loop twice toward the degree, we can extend any admissible $K$ to a \emph{4-factor}, a spanning subgraph in which every vertex has degree four.
At each vertex $u$ we need $(4-\deg_K(u))/2$ loops, an integer between zero and two and at most one wherever only one loop is available.
Conversely, deleting the loops of a 4-factor leaves even degrees everywhere and degree at least two at each vertex with only one available loop.
Both operations preserve weight, and a 4-factor exists since the set of all original edges is admissible.

We now apply Tutte's reduction~\cite{Tutte} to represent 4-factors by perfect matchings in a graph $\Gamma_T$ with edge weights $w$.
We replace each vertex $u$ by four copies $u_1,\ldots,u_4$, one for each incidence at $u$ in a 4-factor.
For each edge $e=uv$, we introduce two adjacent vertices $p_e,q_e$ and join $p_e$ to the four copies of $u$ and $q_e$ to the four copies of $v$ (Figure~\ref{matchingfig}).
For a loop the two sets of copies coincide.
We give each edge $p_eu_i$ weight $c_e$ (zero for a loop) and all other edges weight zero.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[every node/.style={font=\small}]
\foreach \i in {1,2,3,4}{
  \draw (-2.8,1.75-.7*\i) -- (-1,0);
  \draw (2.8,1.75-.7*\i) -- (1,0);
  \fill (-2.8,1.75-.7*\i) circle (1.7pt) node[left] {$u_{\i}$};
  \fill (2.8,1.75-.7*\i) circle (1.7pt) node[right] {$v_{\i}$};
}
\draw[thick] (-1,0)--node[above] {$0$} (1,0);
\fill (-1,0) circle (2pt) node[below=3pt] {$p_e$};
\fill (1,0) circle (2pt) node[below=3pt] {$q_e$};
\node at (-1.65,1.02) {$c_e$};
\node at (1.65,1.02) {$0$};
\end{tikzpicture}
\caption{The edges of $\Gamma_T$ corresponding to $e=uv$, with their matching weights.}\label{matchingfig}
\end{figure}

Given a perfect matching $P$ of $\Gamma_T$, we select $e$ if and only if $p_eq_e\notin P$.
In this case $P$ matches $p_e$ and $q_e$ to copies of the respective endpoints, using two distinct copies of the same vertex for a loop.
Since $P$ matches all four copies of each vertex, the selected edges form a 4-factor.
Conversely, given a 4-factor, we assign its four incidences at each vertex bijectively to the four copies and match $p_e$ to $q_e$ for each omitted edge.
Each selected edge $e$ contributes $c_e$ to $w(P)$, so deleting the zero-weight loops leaves an admissible set $K$ of weight $w(P)$.
By~(\ref{cost}), the corresponding set $J$ satisfies
$$\operatorname{cost}_T(J)=C_T+c(K)=C_T+w(P).$$
A minimum-weight perfect matching $P$ therefore yields a minimum-weight admissible set $K^*$ and a minimizer $J^*=\{e\in E(G):p_eq_e\notin P\}$.
Since each vertex of $G$ has degree at most four and is split at most once, both graphs $\G$ and $\Gamma_T$ have $O(n)$ vertices and edges with weights in $\{-1,0,1\}$.
\end{proof}

\subsection{Bounding the Minimum by an Average of Feasible Costs}\label{fractional-bound}

Let $K$ be a random member of the family $\mathcal K_T$ of admissible sets in $\G$.
For any distribution on $\mathcal K_T$, the expected cost of the resulting walk is at least the minimum $f(T)$.
In $\G$ we can compute this expectation from the individual edge probabilities.
For instance, the probability of saving a traversal on a pair $S=\{e,f\}$ is $\Pr(c_S\in K)$, which in general we cannot infer from $\Pr(e\in K)$ and $\Pr(f\in K)$ alone.
Let $\mathbf1_K$ denote the incidence vector of $K$.
If $K$ takes the values $K_i$ with probabilities $\lambda_i\geq0$ summing to one, then the vector of edge probabilities is
$$y=\sum_i\lambda_i\mathbf1_{K_i},\qquad y_e=\Pr(e\in K)=\sum_{i:e\in K_i}\lambda_i.$$
Thus the possible vectors $y$ are precisely the points of the polytope
$$\mathcal P_T=\operatorname{conv}\{\mathbf1_K:K\in\mathcal K_T\}.$$

For $y\in[0,1]^{E(\G)}$, define
\begin{equation}\label{phi}
\Phi(y)=C_T+\sum_{e\in E(\G)}c_e y_e.
\end{equation}
If $y=\sum_i\lambda_i\mathbf1_{K_i}\in\mathcal P_T$ and $J_i$ corresponds to $K_i$, then by~(\ref{cost}),
$$\Phi(y)=\sum_i\lambda_i\bigl(C_T+c(K_i)\bigr)
         =\sum_i\lambda_i\operatorname{cost}_T(J_i).$$
This average is at least $f(T)$, with equality if we choose a minimizer with probability one. Hence
\begin{equation}\label{fractional-cost}
f(T)=C_T+\min_{x\in\mathcal P_T}c^\top x\leq\Phi(y)\qquad(y\in\mathcal P_T).
\end{equation}

To check whether $y\in\mathcal P_T$ without specifying a distribution on $\mathcal K_T$, we use two properties of admissible sets.
At the root and at every triple center $u$, the expected degree $y(\delta_{\G}(u))$ must be at least two.
Moreover, since $K$ has even degree at every vertex, it meets each cut $C$ of $\G$ in an even number of edges.
Thus for any $F\subseteq C$ of odd cardinality, $K$ must contain an edge of $C\setminus F$ or omit an edge of $F$.
The expected number of such edges satisfies
\begin{equation}\label{odd}
y(C\setminus F)+|F|-y(F)\geq1.
\end{equation}
The following lemma shows that these degree and cut inequalities also suffice.

\begin{lemma}\label{match}
Let $y\in[0,1]^{E(\G)}$ satisfy $y(\delta_{\G}(u))\geq2$ at $u=r$ and at every center $u$ of a triple.
Suppose that~(\ref{odd}) holds for every cut $C$ of $\G$ and every odd-cardinality subset $F\subseteq C$.
Then $y\in\mathcal P_T$.
Consequently, a minimum-weight admissible set $K^*$ satisfies $c(K^*)\leq\sum_{e\in E(\G)}c_e y_e$.
\end{lemma}

\begin{proof}
Let $P_{\rm PM}(\Gamma_T)$ be the convex hull of the incidence vectors of perfect matchings of $\Gamma_T$.
To project this polytope onto $\mathcal P_T$, we use the selection rule of Lemma~\ref{integer-match}.
For $x\in P_{\rm PM}(\Gamma_T)$ and $e=uv\in E(\G)$, set
\begin{equation}\label{projection}
(L_Tx)_e=\sum_{i=1}^4x_{p_eu_i}=1-x_{p_eq_e}.
\end{equation}
The second equality follows from the degree equation at $p_e$.
For a perfect matching $P$, the vector $L_T\mathbf1_P$ thus records precisely the edges $e\in E(\G)$ with $p_eq_e\notin P$.
By Lemma~\ref{integer-match}, these vectors are exactly the incidence vectors of the admissible sets.
Taking convex hulls gives
$$\mathcal P_T=L_T(P_{\rm PM}(\Gamma_T)).$$

To construct $x\in P_{\rm PM}(\Gamma_T)$ with $L_Tx=y$, we first extend $y$ to the zero-weight loops of Section~\ref{integer-reduction}.
At each vertex $u$ we distribute $(4-y(\delta_{\G}(u)))/2$ among its loops, assigning each a value in $[0,1]$.
Since $0\leq y(\delta_{\G}(u))\leq4$, this total lies in $[0,2]$.
At the root and at each triple center, where only one loop is available, the degree hypothesis gives a total of at most one.
In the resulting vector $\widetilde y$, the values at each vertex sum to four when we count loops twice.
For each edge $e=uv$, including loops, we set
$$x_{p_eq_e}=1-\widetilde y_e,\qquad
x_{p_eu_i}=\widetilde y_e/4,\qquad
x_{q_ev_j}=\widetilde y_e/4
\qquad(1\leq i,j\leq4).$$
Then $x\geq0$, and the incident values sum to $1-\widetilde y_e+4\widetilde y_e/4=1$ at $p_e$ and $q_e$ and to $4/4=1$ at each vertex copy.
By Edmonds' characterization of the perfect matching polytope~\cite{Edmonds}, it remains to prove $x(\delta_{\Gamma_T}(R))\geq1$ for every odd set $R\subseteq V(\Gamma_T)$.

\emph{Case 1. Some vertex $u$ has $i$ copies in $R$, with $1\leq i\leq3$.}
For each incidence of an edge $e$ at $u$, at least $\min\{i,4-i\}$ of the four edges to the copies of $u$ cross the cut, each with value $\widetilde y_e/4$.
Summing over the incidences at $u$ and counting each loop twice, we obtain a contribution of at least $\min\{i,4-i\}\geq1$.

\emph{Case 2. For each vertex, all four copies lie on the same side of the cut.}
Let $U$ consist of the vertices of $\G$ whose four copies belong to $R$, and put $C=\delta_{\G}(U)$.
Let $F$ consist of the edges $e$, including loops, for which exactly one of $p_e,q_e$ belongs to $R$.
Apart from the $4|U|$ copies and one vertex for each $e\in F$, all vertices of $R$ occur in pairs $p_e,q_e$.
Hence $|F|\equiv |R|\pmod 2$.
If $e\in F\setminus C$, all copies of its endpoints lie on one side of the cut.
The edge $p_eq_e$ and the four edges from the other side to these copies then contribute $1-\widetilde y_e+4\widetilde y_e/4=1$.

We may therefore assume that $F\subseteq C$.
Since $|F|$ is odd, $C$ is a nonempty cut of $\G$.
For each $e\in F$, the edge $p_eq_e$ contributes $1-y_e$.
For each $e\in C\setminus F$, the vertices $p_e$ and $q_e$ lie on the same side, so four edges to the copies of one endpoint cross the cut and contribute $y_e$.
Summing these contributions and applying~(\ref{odd}), we obtain
$$x(\delta_{\Gamma_T}(R))\geq |F|-y(F)+y(C\setminus F)\geq1.$$

Thus $x\in P_{\rm PM}(\Gamma_T)$, and~(\ref{projection}) gives $L_Tx=y$.
Hence $y\in\mathcal P_T$, and the cost inequality follows from~(\ref{fractional-cost}) and $f(T)=C_T+c(K^*)$.
\end{proof}

\subsection{Constructing the Fractional Solution}\label{initial-section}

To satisfy the cut inequalities of Lemma~\ref{match}, we start with edge values in $[1/3,2/3]$.
Each edge $e$ of a cut $C$ contributes either $y_e$ or $1-y_e$ to~(\ref{odd}).
Since both are at least $1/3$, the inequality holds whenever $|C|\geq3$.
For a 2-cut $C=\{e,f\}$, the choices $F=\{e\}$ and $F=\{f\}$ give $y_f\geq y_e$ and $y_e\geq y_f$, respectively.
Thus on each 2-cut of $\G$ we must give both edges the same value.

\begin{observation}\label{small}
The graph $\G$ has no bridges.
Each 2-cut of $\G$ consists either of two connecting edges or of two original edges forming a 2-cut of $G$.
\end{observation}

\begin{proof}
Since the original edges form an even set in $\G$, every cut contains an even number of them.
Thus a bridge could only be a connecting edge $c_S=uu_S$.
To find a walk from $u$ to $u_S$ avoiding $c_S$, we choose one original edge at each endpoint.
By 2-connectivity, their other endpoints in $G$ are joined by a path in $G-\{u\}$.
We obtain the desired walk by following the two chosen edges and this path in $\G$, inserting a connecting edge whenever we pass between the two halves of a split vertex.
By the same parity argument, a 2-cut meeting the original edges consists of two such edges.
Contracting all connecting edges therefore preserves this cut and gives a 2-cut of $G$.
\end{proof}

To save $1/3$ per edge of $M\subseteq E_1$, we will raise $y_e$ to one on $M$.
Since an edge in $M\cap F$ will then contribute zero to~(\ref{odd}), we use Property~\ref{suff} to bound the contribution from edges outside $M$.

\begin{observation}\label{split-cut}
For $M\subseteq E_1$, Property~\ref{suff} holds if and only if every cut of $\G$ meeting $M$ contains at least three edges outside $M$.
\end{observation}

\begin{proof}
The edges of $M$ keep their endpoints, so every cut of $\G$ meeting $M$ restricts to a cut of $G$ meeting $M$.
Fix such a cut $C$ of $G$ and consider where to place the new vertex $u_S$ for each pair $S$ centered at $u$.
If $C$ meets $S$, at least one edge of $S\cup\{c_S\}$ must cross, since a path through $u_S$ joins opposite sides.
We place $u_S$ on the side of $u$ unless $S\subseteq C$, in which case we place it on the opposite side.
Then $S\cup\{c_S\}$ contributes exactly one edge if $C$ meets $S$ and none otherwise.
The choices for different pairs are independent, and all other original edges keep their endpoints.
Thus the minimum number of crossing edges outside $M$ is $|C\setminus M|$ with each pair contained in $C$ counted only once.
This is exactly the maximum number of edges we can choose from $C\setminus M$ without choosing both edges of any pair.
The equivalence now follows from the definition of Property~\ref{suff}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{fixed}]
By Lemma~\ref{integer-match}, a single minimum-weight perfect matching suffices to find $J^*$.
To bound $f(T)$, fix $M\subseteq E_1$ satisfying Property~\ref{suff}.
We first seek a contribution of $4/3$ from every group except the root group, allowing~(\ref{odd}) to fail on 2-cuts.
To define $y^0$, we choose a back edge ending at $r$, preferring a special one if available.
We assign $2/3$ to this edge, to all tree edges and to all connecting edges, and $1/3$ to the remaining back edges.
At the root, the tree edge and the chosen back edge have value $2/3$ each, as do both tree edges at every triple center.
In each case the other two edges have value $1/3$, so the degree sum is two.
By~(\ref{weights}) and~(\ref{phi}), a singleton $\{e\}$ contributes $2-y_e^0$ to $\Phi(y^0)$, a pair $S$ contributes $2-y_{c_S}^0$, and each larger group contributes the sum of its edge values.

\begin{table}[htb]
\centering
\small
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{lc}
\hline
Group & Contribution to $\Phi(y^0)$\\
\hline
Singleton & $2-2/3=4/3$\\
Pair & $2-2/3=4/3$\\
Triple & $2/3+1/3+1/3=4/3$\\
Root group & $2/3+2/3+1/3+1/3=2$\\
\hline
\end{tabular}
\caption{Contribution of each type of group to the initial cost $\Phi(y^0)$.}\label{initial-contributions}
\end{table}

As Table~\ref{initial-contributions} shows, the root group contributes two and each of the other $n-2$ groups contributes $4/3$.
Summing over the groups gives
\begin{equation}\label{first}
\Phi(y^0)=(n-2)\frac43+2=\frac{4n-2}{3}.
\end{equation}

By Observation~\ref{small}, $\G$ has no bridges and each 2-cut consists of two connecting edges or corresponds to a 2-cut of $G$.
The connecting edges already have value $2/3$, and every cut of $G$ contains a tree edge of value $2/3$.
Thus $y^0$ can violate~(\ref{odd}) only when a 2-cut contains a tree edge and a back edge of value $1/3$.
We obtain $y^1$ by setting the value of every special back edge to $2/3$.
Both edges of each 2-cut now have value $2/3$, and all larger cuts still satisfy the inequalities since every value lies in $[1/3,2/3]$.
No degree sum has decreased, so $y^1\in\mathcal P_T$ by Lemma~\ref{match}.

To compute the increase in $\Phi$, let $k_u$ be the number of special back edges ending at $u$.
A back edge in a pair has weight zero, so raising its value leaves $\Phi$ unchanged.
In a triple each special back edge has weight one and adds $1/3$ to the cost.
If $k_r>0$, one special back edge at the root already has value $2/3$ in $y^0$, so the increase at the root is $(k_r-1)/3$.
Thus $\Phi(y^1)=\Phi(y^0)+Q/3$, where the count $Q$ of Section~\ref{choice} is
\begin{equation}\label{charge}
Q=\max\{0,k_r-1\}+\sum_{u\text{ a triple center}} k_u.
\end{equation}

Finally, we set $y_e=1$ for $e\in M$ and $y_e=y^1_e$ otherwise.
Since each $e\in M$ has weight $-1$ and $y^1_e=2/3$, we save $1/3$ per edge.
The degree inequalities still hold, and only cuts meeting $M$ need to be checked.
By Property~\ref{suff} and Observation~\ref{split-cut}, every such cut contains at least three edges outside $M$.
Each still contributes at least $1/3$ to~(\ref{odd}) for every choice of $F$, so $y\in\mathcal P_T$ by Lemma~\ref{match}.
By~(\ref{fractional-cost}) and~(\ref{first}),
\begin{equation*}
f(T)\leq\Phi(y)=\Phi(y^1)-\frac{|M|}{3}
=\frac{4n-2}{3}+\frac{Q-|M|}{3}.\qedhere
\end{equation*}
\end{proof}

It remains to choose a tree $T$ and a set $M$ satisfying Property~\ref{suff} with $Q-|M|\leq n_2-1$.

\section{Constructing the Search Tree}\label{ideas}

Fix a simple 2-connected graph $G$ with degrees in $\{2,4\}$ and a root $r$ of degree 4.
Our goal is to construct a depth-first search tree $T$ rooted at $r$ and a set $M$ of singleton edges as in Theorem~\ref{structure}.
For this tree,~(\ref{balance}) gives $f(T)\leq(4n+n_2-3)/3$, as required in~(\ref{target}).

In Section~\ref{countsec} we bound the extra cost of 2-cuts when the search gives priority to their edges.
In Section~\ref{selection} we use the remaining freedom in the search order to find one singleton edge in each nonsingleton member of $\A$.
Finally, in Section~\ref{joint} we show that these edges form a set $M$ satisfying Property~\ref{suff}, completing the proof of Theorem~\ref{structure}.

\subsection{Bounding the Cost of Two-Edge Cuts}\label{countsec}

We bound the extra cost $Q/3$ of the 2-cuts in terms of the number $L$ of minimal sets introduced in Section~\ref{choice}.
Recall that a \emph{shore} is the side of a 2-cut that excludes $r$.
We write
\begin{equation}\label{family}
\mathcal F_r=\{V\}\cup\{X\subseteq V\setminus\{r\}:|\delta(X)|=2\},
\qquad
\A=\min_{\subseteq}\mathcal F_r,\qquad L=|\A|,
\end{equation}
where $\min_{\subseteq}$ denotes the family of inclusion-minimal members.
If two shores $X,Y$ intersect, then $X\cap Y$ and $X\cup Y$ are both nonempty and exclude $r$.
By submodularity and the absence of bridges,
$$4=|\delta(X)|+|\delta(Y)|\geq|\delta(X\cap Y)|+|\delta(X\cup Y)|\geq4.$$
In particular, $X\cap Y$ is a shore, so $\mathcal F_r$ is closed under nonempty intersections and the members of $\A$ are pairwise disjoint.
Since $\deg_G(r)=4$, the $n_2$ vertices of degree two give precisely the singleton members of $\A$.
This leaves $L-n_2$ nonsingleton members, with $\A=\{V\}$ if there are no 2-cuts.

A search \emph{gives preference to special edges} if it follows a special edge to an unvisited neighbor whenever possible.
The following bound holds regardless of how we break ties.

\begin{lemma}\label{count}
For every depth-first search tree $T$ rooted at $r$ that gives preference to special edges, the quantity $Q$ in~(\ref{charge}) satisfies $Q\leq L-1$.
\end{lemma}

\begin{proof}
Fix such a tree $T$.
For each vertex $u$ whose contribution to $Q$ in~(\ref{charge}) is $j>0$, we will select $j+1$ pairwise disjoint shores, each excluding $u$ and joined to it by an edge.
We will show that the selected shores and $V$ form a tree under inclusion in which all shores selected at the same vertex have a common parent.
Each internal node with $d$ children then accounts for at most $d-1$ units of $Q$, so it suffices to bound the number of leaves.

For each $e\in E$, let $B_e$ be the set of back edges whose fundamental cycles contain $e$.
For a back edge $b$ we have $B_b=\{b\}$, while for a tree edge $e=uv$ directed from $u$ to $v$ we have $\delta(T_v)=\{e\}\cup B_e$.
Since $G$ has no bridges, $B_e\ne\emptyset$.
We claim that two distinct edges $e,f$ form a 2-cut if and only if $B_e=B_f$.
Indeed, if $\{e,f\}$ is a cut, each fundamental cycle contains both edges or neither.
Conversely, if $B_e=B_f$, at least one of the two edges is a tree edge, say $e=uv$.
If $f$ is a back edge, then $\delta(T_v)=\{e,f\}$.
If $f$ is a tree edge with child endpoint $w$, then
$$\delta(T_v\mathbin{\triangle}T_w)=\delta(T_v)\mathbin{\triangle}\delta(T_w)=\{e,f\},$$
where $\triangle$ denotes symmetric difference.

Fix a vertex $u$ contributing $j>0$ to $Q$.
For each special back edge $b$ ending at $u$, choose $f_b$ such that $\{b,f_b\}$ is a 2-cut.
Every cut meets $T$, so $f_b$ is a tree edge, and $B_{f_b}=B_b=\{b\}$.
Thus $f_b$ lies on the tree path from $u$ to the other end of $b$.
We select the subtree below $f_b$, which has boundary $\{b,f_b\}$ and is joined to $u$ by $b$.
The selected subtrees are pairwise disjoint.
Indeed, if two of them met, one would contain the other, so both back edges would leave the larger subtree even though its boundary contains only one back edge.
For $u=r$ we now have the required $k_r=j+1$ shores.

If $u\ne r$, then $u$ is a triple center and $k_u=j$, so we need one more shore.
We obtain it from the tree edge $t=uv$ joining $u$ to its only child $v$.
When the search first reached $u$, the other end of each of the $k_u$ special back edges was still unvisited.
Since $k_u>0$, the search had to follow a special edge, so $t$ itself is special.
Choose $t'$ such that $\{t,t'\}$ is a 2-cut.
Both back edges of the triple belong to $B_t=B_{t'}$, so $t'$ is a tree edge, say $t'=pw$.
The tree paths of both fundamental cycles start at $u$ with $t$ and pass through $t'$.
Hence $T_w\subsetneq T_v$, and taking the symmetric difference of the two subtree cuts gives
$$\delta(T_v\setminus T_w)=\{t,t'\}.$$
We select $T_v\setminus T_w$ as the extra shore, since it contains $v$ and is joined to $u$ by $t$.
Every edge on the path from $u$ to $w$ belongs to both fundamental cycles, whereas $B_{f_b}=\{b\}$ for each special back edge $b$ ending at $u$.
Thus each $f_b$ lies strictly below $t'$, and all $j$ previously selected shores lie in $T_w$, disjoint from the extra shore (Figure~\ref{shores}).

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,vertex/.style={circle,fill=black,inner sep=1.6pt},every node/.style={font=\small}]
\fill[black!9,rounded corners] (-2.25,-.47) rectangle (2.25,-1.54);
\fill[black!9,rounded corners] (-3.1,-2.7) rectangle (-.55,-3.73);
\fill[black!9,rounded corners] (.55,-2.7) rectangle (3.1,-3.73);
\node[vertex,label=above:$u$] (u) at (0,0) {};
\node[vertex,label=right:$v$] (v) at (0,-.75) {};
\node[vertex,label=right:$p$] (p) at (0,-1.31) {};
\node[vertex,label=above right:$w$] (w) at (0,-1.98) {};
\draw (u)--node[left]{$t$}(v) (p)--node[left]{$t'$}(w);
\draw[densely dotted,thick] (v)--(p);
\node at (-1.26,-1.02) {$T_v\setminus T_w$};
\foreach \i/\s in {1/-1,2/1}{
 \coordinate (c\i) at (1.8*\s,-2.38);
 \node[vertex] (d\i) at (1.8*\s,-3.08) {};
 \draw[densely dotted,thick] (w)--(c\i);
 \draw (c\i)--node[right]{$f_{b_{\i}}$}(d\i);
 \draw[dashed] (u) .. controls (4.7*\s,-.14) and (4.95*\s,-2.65) .. (d\i);
 \node at (4.35*\s,-1.65) {$b_{\i}$};
 \node at (1.8*\s,-3.46) {shore $\i$};
}
\end{tikzpicture}
\caption{The three shores for $k_u=2$, with back edges dashed and tree paths dotted.}\label{shores}
\end{figure}

We next show that any two selected shores are disjoint or nested.
To each selected shore with boundary $\{e,f\}$ we associate the set $B_e=B_f$.
These sets are distinct for different selections.
The singleton sets $\{b\}$ correspond to different back edges, and each extra shore corresponds to a set $B_t$ containing both back edges of a triple.
If $B_{t_1}=B_{t_2}$ for two such tree edges, they lie on the tree path of a common fundamental cycle, so we may assume that $t_1$ lies above $t_2$.
Then the fundamental cycle of either back edge of the lower triple contains $t_2$ but not $t_1$, a contradiction.
In particular, no two selected shores share a boundary edge.

Suppose now that two selected shores $X,Y$ intersect and neither contains the other.
Since $r\notin X\cup Y$, we obtain a partition of $V$ into four nonempty sets
$$X\cap Y,\qquad X\setminus Y,\qquad Y\setminus X,\qquad V\setminus(X\cup Y).$$
We identify the vertices within each set and discard loops.
Every remaining edge belongs to $\delta(X)\cup\delta(Y)$, so the resulting connected multigraph has at most four edges.
Each vertex has degree at least two because its incident edges form a cut of $G$.
The multigraph is therefore a 4-cycle.
Deleting any two edges of the cycle leaves two components, and the union of the parts in either component defines a 2-cut in $G$.
It follows that $B_e$ is the same for all four edges, contrary to the distinct sets associated with $X$ and $Y$.

We now order the selected shores and $V$ by inclusion, taking $V$ as the root and the smallest strict superset of each shore as its parent.
Suppose a node $X$ of this tree properly contains a shore selected at $u$.
The edge joining that shore to $u$ cannot lie in $\delta(X)$, since the two boundaries are disjoint.
Hence $u\in X$.
For any other shore $Y$ selected at $u$, the edge joining $u$ to $Y$ likewise has both ends in $X$.
Thus $X$ and $Y$ intersect, and since $u\in X\setminus Y$, we have $Y\subsetneq X$.
It follows that all shores selected at $u$ have the same strict supersets in the tree and hence the same parent.

Suppose the $d(X)$ children of an internal node $X$ were selected at $m$ distinct vertices.
If one of these vertices contributes $j$ to $Q$, exactly $j+1$ of the children were selected there.
Thus the $m$ vertices contribute $d(X)-m\leq d(X)-1$ in total.
If the tree has $h$ leaves, summing over the internal nodes gives
$$Q\leq\sum_{X\text{ internal}}(d(X)-1)=h-1,$$
since the child counts sum to the number of edges in the tree.
This identity also holds when $V$ is the only node and $h=1$.
Each leaf belongs to $\mathcal F_r$ and hence contains a member of $\A$.
The leaves are pairwise disjoint, so $h\leq L$ and $Q\leq L-1$.
\end{proof}

\subsection{Ordering the Search Within a Minimal Set}\label{selection}

By Lemma~\ref{count}, we may break ties freely as long as we give preference to special edges.
We use this freedom to find a singleton edge in each nonsingleton $A\in\A$.
Consider a nonleaf of maximum depth in a depth-first search tree.
All its children are leaves, so any back edge ending at this vertex would be parallel to a tree edge.
Since $G$ is simple, each edge from this vertex to a child forms a singleton group, and neither endpoint centers a star.
To apply the same argument within $A$, we choose a set $D\subsetneq A$ with exactly four edges leaving it.
The difficulty is that a tree path may leave $D$ and return at a new vertex.
We arrange the search so that this happens at most once and show how to find the desired edge even in that case.

\begin{lemma}\label{choose}
The search described below constructs a depth-first search tree $T$ rooted at $r$ that gives preference to special edges.
For each nonsingleton $A\in\A$ first visited at $a$, one can find a set $D=D(A)\subseteq A\setminus\{a\}$ and an edge $e_D\in E(T)\cap E(G[D])$ with the following properties.
\begin{enumerate}
\item[(i)] $|D|\geq4$, $|\delta_G(D)|=4$, $G-D$ is connected, and $|\delta_G(X)|\geq6$ for every $X\subsetneq D$ with $|X|\geq2$.
\item[(ii)] Neither end of $e_D$ is the center of a star.
\end{enumerate}
The tree, the sets and the edges can all be found in polynomial time.
\end{lemma}

\begin{proof}[Proof of Lemma~\ref{choose}]
\textbf{(i)} Fix a nonsingleton $A\in\A$.
If a 2-cut separated two vertices of $A$, its shore would meet $A$ in a nonempty proper subset belonging to $\mathcal F_r$, contrary to the minimality of $A$.
Since every cut has even size, $|\delta(X)|\geq4$ for every nonempty proper subset $X$ of $A$.
In particular, each vertex of $A$ has degree four and no edge of $G[A]$ is special.
To see that $|A|\geq5$, observe that $G$ is simple and $|\delta(A)|\leq2$, so
$$\binom{|A|}{2}\geq |E(G[A])|=2|A|-|\delta(A)|/2\geq2|A|-1.$$
Let $a$ be the first vertex visited in $A$ and let $s$ be the number of edges from $a$ to $V\setminus A$.
If $A=V$, then $a=r$ and $s=0$.
Otherwise the two edges of $\delta(A)$ have distinct endpoints in $A$, as a common endpoint would be a cut vertex.
The search enters $A$ along one of these edges, so $s=1$.
In both cases $|\delta(A)|=2s$.
When we remove $a$ from $A$, the boundary loses these $s$ edges and gains the $4-s$ edges from $a$ to $A\setminus\{a\}$, so
\begin{equation}\label{entry}
|\delta(A\setminus\{a\})|=|\delta(A)|-s+(4-s)=4.
\end{equation}

By~(\ref{entry}) and $|A|\geq5$, we can choose a smallest set $D\subseteq A\setminus\{a\}$ with $|D|\geq2$ and $|\delta(D)|=4$.
A set of two or three vertices of degree four in a simple graph has at least six edges leaving it, so $|D|\geq4$.
For each $X\subsetneq D$ with $|X|\geq2$, the cut $\delta(X)$ has size at least four because $X$ is a nonempty proper subset of $A$.
The minimality of $D$ excludes equality, so $|\delta(X)|\geq6$ by parity.
In particular, if $j$ edges incident with $v\in D$ leave $D$, then
$$6\leq|\delta(D\setminus\{v\})|=4-j+(4-j)=8-2j.$$
Hence $j\leq1$, and every vertex of $D$ has at least three neighbors in $D$.

Put $U=A\setminus D$.
Each component of $G[D]$ or $G[U]$ is a nonempty proper subset of $A$ and thus has at least four edges leaving it.
Since $|\delta(D)|=4$ and $|\delta(U)|\leq|\delta(A)|+|\delta(D)|\leq6$, both graphs are connected.
If $A=V$, then $G-D=G[U]$.
Otherwise $|\delta(A)|=2$ and every component of $G-A$ has at least two edges to $A$.
Thus $G-A$ is connected, and the edge along which the search entered $A$ joins it to $a\in U$.
In either case $G-D$ is connected.

We can find $D$ as soon as the search reaches $a$.
For each edge of $G[A\setminus\{a\}]$, we minimize
$$(n+1)|\delta(X)|+|X|$$
over all sets $X\subseteq A\setminus\{a\}$ containing both endpoints of the edge.
To do so, we contract the two endpoints to a source and all vertices outside $A\setminus\{a\}$ to a sink.
Each original edge has capacity $n+1$.
For each vertex of $A\setminus\{a\}$ we add an edge of capacity one to the sink, so two such edges leave the source.
A cut with source side $X$ then has the stated capacity.
Since $|X|\leq n$, we minimize $|\delta(X)|$ first and use $|X|$ to break ties.
Every candidate satisfies $|\delta(X)|\geq4$, and a smallest feasible $D$ is a candidate for any edge of the connected graph $G[D]$.
Thus the source side of a cut of minimum capacity over all these computations gives the desired set.
As the members of $\A$ are disjoint, we need at most $|E|\leq2n$ minimum-cut computations for the entire block.
\end{proof}

We now choose the order of the visits inside $A$.
Since no edge of $G[A]$ is special, only the unused edge of $\delta(A)$, if any, can take precedence over the prescribed order.
If it leads to an unvisited vertex, we follow it and resume the prescribed order on returning.
Both boundary vertices in $A$ have already been visited when we leave, so the search cannot discover another vertex of $A$ during this excursion.
We are therefore free to choose the path $P$ in $G[U]$ from $a$ to a neighbor of $D$.
In Algorithm~\ref{alg:order} we choose $P$ so that, when the search enters $D$, each component of the graph induced by the unvisited vertices outside $D$ has at most two edges to $D$.
With one of the four boundary edges already used for entry, at most one component can have two such edges.
Only this component can contain the interior of a tree path that leaves $D$ and returns at a new vertex.

\begin{procedure}{alg:order}{Ordering the visits in a nonsingleton $A\in\A$}
{The graph $G$, a nonsingleton $A\in\A$ and the state of the search upon its first visit to $A$, at vertex $a$.}
{The order of the next visits in $A$, subject throughout to the priority of special edges.}
\item Choose a smallest $D\subseteq A\setminus\{a\}$ with $|D|\geq2$ and $|\delta(D)|=4$.
  Put $U=A\setminus D$.
\item Find a path $P$ in $G[U]$ from $a$ to a neighbor of $D$ such that each component of $G[U\setminus V(P)]$ has at most two edges to $D$.
\item Follow $P$ and enter $D$ at a neighbor $x$ of the last vertex of $P$.
\item If a component $W$ of the graph induced by the unvisited vertices outside $D$ has two edges to $D$, denote their endpoints in $D$ by $p,q$, with $p$ chosen closest to $x$ in $G[D]$.
  Follow a shortest path in $G[D]$ from $x$ to $p$.
  If $pq\in E$, visit $q$ next.
\item Continue depth-first search, preferring unvisited neighbors in $D$ whenever the current vertex lies in $D$.
\end{procedure}

\begin{proof}[Proof of Lemma~\ref{choose} (continued)]
\textbf{(ii)} To construct the path $P$ in Algorithm~\ref{alg:order}, we run an auxiliary depth-first search in $G[U]$ rooted at $a$.
We give each vertex of $U$ weight equal to its number of neighbors in $D$.
Since at most one edge of $\delta(D)$ leaves $A$, the total weight is three or four.
We extend $P$ from $a$ down the tree, always following a child whose subtree has weight at least three if one exists.
There is at most one such child.
If there is none, we stop at the current vertex if it has positive weight and otherwise descend to any child whose subtree has positive weight.
The current subtree always has positive weight, so $P$ ends at a neighbor of $D$ and may consist of $a$ alone.
Since no edge joins distinct branches of the tree, each component of $G[U\setminus V(P)]$ lies in a subtree we passed over and hence has at most two edges to $D$.

When Algorithm~\ref{alg:order} enters $D$ at $x$, the unvisited vertices in $U$ are precisely $U\setminus V(P)$.
At most one edge joins $V\setminus A$ to $A\setminus\{a\}$.
Thus unvisited vertices outside $A$ can neither join two components left by $P$ nor give one of them an additional edge to $D$.
A component wholly outside $A$ has at most one edge to $D$.
Hence at most one unvisited component $W$ outside $D$ has two edges to $D$, and none has more.
If $W$ exists, let $p,q$ be the endpoints in $D$ of its two edges to $D$, with $p$ closest to $x$ in $G[D]$ (Figure~\ref{entryfig}).
Since each vertex of $D$ has at most one neighbor outside $D$, the vertices $x,p,q$ are distinct.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={font=\small},
  pt/.style={circle,fill=black,inner sep=1.55pt},
  part/.style={rounded corners=5pt,draw=black!55,fill=black!6}]
\draw[part] (5.4,-2.65) rectangle (10.1,.52);
\draw[part] (0,-2.65) rectangle (3.15,-.68);
\node at (9.55,-2.23) {$D$};
\node at (.56,-1.63) {$W$};
\node[pt,label=left:$a$] (a) at (.25,0) {};
\node[pt] (s) at (4.25,0) {};
\node[pt,label=above:$x$] (x) at (6.12,0) {};
\node[pt,label=below right:$p$] (p) at (6.12,-1.12) {};
\node[pt,label=above right:$q$] (q) at (6.12,-2.22) {};
\node[pt] (z) at (9.37,-.5) {};
\node[pt] (out) at (11.32,-.5) {};
\node[pt] (u) at (2.51,-1.12) {};
\node[pt] (v) at (2.51,-2.22) {};
\draw[thick] (a) -- node[above] {$P$} (s);
\draw[thick,->,>=stealth,shorten >=2pt] (s) -- (x);
\draw (p) -- (u) (q) -- (v) (z) -- (out);
\draw[densely dotted,thick] (u) .. controls (1.12,-1.12) and (1.12,-2.22) .. (v);
\draw[dashed,thick] (x) .. controls (7.85,0) and (7.85,-1.12) .. (p);
\end{tikzpicture}
\caption{The path $P$ to $D$ and the shortest path from $x$ to $p$ (dashed).}\label{entryfig}
\end{figure}

When $W$ exists, Algorithm~\ref{alg:order} follows a shortest path $x=v_0,\ldots,v_j=p$ in $G[D]$.
By the choice of $p$ the path avoids $q$, and since it is shortest, $v_{j-1}$ is the only previously visited neighbor of $p$ in $D$.
Thus $p$ has at least two unvisited neighbors in $D$ and hence a child in $D$.
If $pq\in E$, the search next visits $q$.
Only $p$ and $v_{j-1}$ can then be previously visited neighbors of $q$ in $D$, since an edge $v_iq$ with $i\leq j-2$ would give a path of length $i+1<j$ from $x$ to $q$, contrary to the choice of $p$.
Since $q$ has three neighbors in $D$, it too has a child in $D$.

We now restrict $T$ to $D$, whether or not $W$ exists.
Since $G[D]$ is connected, the search visits every other vertex of $D$ before it finishes exploring the subtree rooted at $x$.
Thus all these vertices are descendants of $x$ in $T$.
We form a tree $T_D$ rooted at $x$ by taking the nearest strict ancestor in $D$ as the parent of each $v\in D\setminus\{x\}$.
If an edge of $T_D$ is absent from $T$, the corresponding path in $T$ has at least one internal vertex, and all its internal vertices lie outside $D$.
They were unvisited at entry and belong to a single component with two edges to $D$.
Hence $W$ must exist, and the path joins $p$ and $q$.
Since the search visits $p$ before $q$ and follows $pq$ whenever $pq\in E$, the only possible new edge of $T_D$ goes from $p$ to $q$, and it can occur only if $pq\notin E$.

Let $w$ be a nonleaf of maximum depth in $T_D$, so all its children are leaves.
We need a child $\ell$ of $w$ for which $w\ell\in E(T)$.
If any edge from $w$ to a child in $T_D$ is absent from $T$, then $w=p$, and we have shown that $p$ has a child in $D$ in the original tree.
Thus we can always choose such an $\ell$ and set $e_D=w\ell$.
Since $\ell$ is a leaf of $T_D$, all its strict descendants in $T$ lie outside $D$.
If a back edge ended at $\ell$, both that edge and the first tree edge on its fundamental cycle from $\ell$ would leave $D$.
This is impossible because $\ell$ has at most one neighbor outside $D$, so $\ell$ does not center a star.

Suppose $w$ centers a star and consider the fundamental cycle of a back edge ending at $w$.
Its tree path contains at most one other vertex of $D$, since every child of $w$ in $T_D$ is a leaf.
At most one edge at $w$ leaves $D$, so one cycle edge at $w$ is $wz$ for some $z\in D$.
By simplicity the rest of the cycle is a path from $w$ to $z$ with a nonempty interior outside $D$.
All its internal vertices are strict descendants of $w$ in $T$, so they were unvisited when the search entered $D$.
They must therefore lie in a component with two edges to $D$, so $W$ exists and $\{w,z\}=\{p,q\}$.
Since $w$ precedes $z$ and $p$ precedes $q$, we have $w=p$ and $z=q$.
Now $pq=wz\in E$, so $q$ has a child in $D$, contradicting the fact that $z$ is a leaf of $T_D$.
Thus neither endpoint of $e_D$ centers a star.

Since the members of $\A$ are disjoint and an excursion outside $A$ discovers no new vertex of $A$, we can apply Algorithm~\ref{alg:order} in all nonsingleton members during the same search.
Apart from the minimum cuts in part~(i), we use only depth-first and breadth-first searches.
Once we have $T$, a traversal that records the nearest ancestor in $D$ gives $T_D$ and hence $e_D$ in polynomial time.
\end{proof}

\subsection{Achieving the Savings Simultaneously}\label{joint}

Each edge $e_D$ chosen in Lemma~\ref{choose} forms a singleton group because its parent endpoint does not center a star.
To save $1/3$ on each of these edges simultaneously, we verify Property~\ref{suff} for the set $M$ of all chosen edges.
By Observation~\ref{split-cut}, it suffices to show that every cut $C$ of $\G$ meeting $M$ contains at least three edges outside $M$.
When $C$ contains several chosen edges, we can count the contributions from their respective sets $D$ separately because these sets are disjoint.

\begin{lemma}\label{deletion}
Fix a tree $T$ as in Lemma~\ref{choose}.
For each nonsingleton $A\in\A$, choose any $D=D(A)$ and $e_D$ as in that lemma.
Let $M$ consist of precisely these edges $e_D$.
Then $|C\setminus M|\geq3$ for every cut $C$ of $\G$ with $C\cap M\ne\emptyset$.
\end{lemma}

\begin{proof}
For each $D$, let $\D$ consist of $D$ and the vertices $u_S$ introduced by splitting pair centers $u\in D$.
For every cut $C$ of $\G$ containing $e_D$, we will show that
\begin{equation}\label{both}
|C\cap E(\G[\D])|\geq3 \qquad\text{and}\qquad |C|\geq4.
\end{equation}
To see how these bounds imply the lemma, let $t=|C\cap M|\geq1$.
If $t=1$, the second inequality in~(\ref{both}) gives $|C\setminus M|\geq4-1=3$.
If $t\geq2$, the first inequality gives at least three cut edges inside each of the $t$ corresponding sets $\D$.
These sets are disjoint and each contains only one edge of $M$, so $|C\setminus M|\geq2t\geq4$.

To prove~(\ref{both}), fix $D$ as in Lemma~\ref{choose} and consider first the original graph $G$.
For a partition of $D$ into two nonempty sets $X,Y$, let $h$ be the number of edges joining $X$ to $Y$.
In $|\delta_G(X)|+|\delta_G(Y)|$ we count these $h$ edges twice and the four edges of $\delta_G(D)$ once, so
\begin{equation}\label{internal}
2h=|\delta_G(X)|+|\delta_G(Y)|-4.
\end{equation}
A singleton part has four edges leaving it, and a larger part has at least six by Lemma~\ref{choose}(i).
Since $|D|\geq4$, at most one part is a singleton.
Thus $h\geq3$, with $h\geq4$ if both parts have size at least two.
Every cut of $G$ separating $X$ from $Y$ contains these $h$ edges and has even size, so its size is at least four.
If neither part is a singleton, the cut must have size greater than four.
Indeed, a cut of size four would consist entirely of edges joining $X$ to $Y$.
Since $G-D$ is connected, all vertices outside $D$ would lie on the same side.
The other side would then be a proper subset of $D$ of size at least two with only four edges leaving it, contrary to Lemma~\ref{choose}(i).

We return to a cut $C$ of $\G$ containing $e_D$.
By Lemma~\ref{choose}(ii), neither endpoint of $e_D$ was split, so the two endpoints remain on opposite sides when we move either end of a connecting edge across the cut.
If no connecting edge inside $\D$ belongs to $C$, we can contract all these edges without changing the number of cut edges inside $\D$.
By~(\ref{internal}), at least three edges join the resulting parts of $D$.
If $C$ contains two or more connecting edges inside $\D$, these edges together with $e_D$ already give the required three.

Suppose now that $uu_S$ is the only connecting edge inside $\D$ that belongs to $C$.
After we contract the other connecting edges inside $\D$, each side contains at least one vertex of $D\setminus\{u\}$, namely an endpoint of $e_D$.
We place $u$ and $u_S$ together on the side with fewer vertices of $D\setminus\{u\}$, breaking ties arbitrarily, and contract $uu_S$.
Since $|D\setminus\{u\}|\geq3$, both parts of $D$ now have size at least two, so $h\geq4$.
Only one endpoint of $uu_S$ has moved, and it is incident with just two original edges.
Hence at least $h-2\geq2$ of the original edges joining the parts already belonged to $C$.
Together with $uu_S$, they give the first inequality in~(\ref{both}).

It remains to rule out $|C|=3$.
If $C$ had size three, all three edges would lie inside $\D$.
The original edges form an even set, so an even number of them cross the cut.
Since $e_D$ is one of them, $C$ would contain two original edges and one connecting edge.
We place the endpoints of this connecting edge together as above, this time contracting all connecting edges in $\G$.
The resulting cut of $G$ has size at most $3-1+2=4$ and separates $D$ into two parts of size at least two.
As we have seen, every such cut has size greater than four, a contradiction.
Thus~(\ref{both}) holds, and the lemma follows.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{structure}]
To identify the special edges in Algorithm~\ref{alg:graph}, we delete each edge $e$ in turn and find all bridges of $G-e$.
Since $G$ is bridgeless, an edge $f$ is a bridge of $G-e$ if and only if $\{e,f\}$ is a 2-cut of $G$.
We can therefore list all 2-cuts, mark the special edges and form $\A$ as in~(\ref{family}) in polynomial time.
The search of Lemma~\ref{choose} gives preference to special edges, so the resulting tree $T$ satisfies $Q\leq L-1$ by Lemma~\ref{count}.
For this tree, we choose one singleton edge $e_D$ in each nonsingleton member of $\A$ as in Lemma~\ref{choose}.
Since these members are pairwise disjoint, the chosen edges form a set $M\subseteq E_1$ of size $L-n_2$.
By Lemma~\ref{deletion} and Observation~\ref{split-cut}, $M$ satisfies Property~\ref{suff}.
Both the search and the choice of the edges take polynomial time by Lemma~\ref{choose}.
\end{proof}

\begin{samepage}
\section{Conclusion}\label{conclusion}

We have proved that the integrality gap of SER is at most $4/3$ for the shortest path metrics of connected simple 4-regular graphs.
By using two-edge and four-edge cuts to guide the depth-first search, we extend the matching approach of Gupta, Sohrabi and Tun\c{c}el~\cite{GST} from 3-connected graphs to this entire class.
Can we find a tour of cost at most $(4/3)\ser(G)$ in polynomial time for every connected simple regular graph $G$, regardless of its degree?
In particular, it would be interesting to determine how the choice of a depth-first search tree can help limit repeated edge traversals as the degree increases.

\end{samepage}


\begin{thebibliography}{99}
\small
\setlength{\parskip}{0pt}
\setlength{\parsep}{0pt}
\setlength{\itemsep}{2.2pt}
\interlinepenalty=10000
\raggedright

\bibitem{Boyd}
S.~Boyd, R.~Sitters, S.~van der Ster and L.~Stougie.
The traveling salesman problem on cubic and subcubic graphs.
\arx{1107.1052v1}, 2011.

\bibitem{BSS}
R.-D.~Buhai, D.~Steurer and O.~Svensson.
A $(4/3-\varepsilon)$-approximation for graphic TSP.
\href{https://hexagonmath.org/2612.01946v3}{Hexagon:2612.01946v3}, 2026.

\bibitem{Chr}
N.~Christofides.
\href{https://doi.org/10.1007/s43069-021-00101-z}{Worst-case analysis of a new heuristic for the travelling salesman problem.}
Technical Report 388, Carnegie Mellon University, 1976.
Reprinted in \emph{Operations Research Forum} \textbf{3} (2022), article 20.

\bibitem{CFN}
G.~Cornu\'ejols, J.~Fonlupt and D.~Naddef.
\href{https://doi.org/10.1007/BF01582008}{The traveling salesman problem on a graph and some related integer polyhedra.}
\emph{Mathematical Programming} \textbf{33} (1985), 1--27.

\bibitem{CLS}
J.~Correa, O.~Larr\'e and J.~A.~Soto.
\href{https://doi.org/10.1137/140972925}{TSP tours in cubic graphs: beyond $4/3$.}
\emph{SIAM Journal on Discrete Mathematics} \textbf{29} (2015), 915--939.

\bibitem{DFJ}
G.~Dantzig, R.~Fulkerson and S.~Johnson.
\href{https://doi.org/10.1287/opre.2.4.393}{Solution of a large-scale traveling-salesman problem.}
\emph{Operations Research} \textbf{2} (1954), 393--410.

\bibitem{DL}
B.~Dun\'{\i}k and R.~Luko\v{t}ka.
\href{https://doi.org/10.1137/15M1032247}{Cubic TSP: a 1.3-approximation.}
\emph{SIAM Journal on Discrete Mathematics} \textbf{32} (2018), 2094--2114.

\bibitem{DKM}
Z.~Dvo\v{r}\'ak, D.~Kr\'al' and B.~Mohar.
\href{https://doi.org/10.4230/LIPIcs.STACS.2017.27}{Graphic TSP in cubic graphs.}
In \emph{Proceedings of STACS 2017}, LIPIcs \textbf{66} (2017), article 27, 1--13.

\bibitem{Edmonds}
J.~Edmonds.
\href{https://doi.org/10.6028/JRES.069B.013}{Maximum matching and a polyhedron with 0,1-vertices.}
\emph{Journal of Research of the National Bureau of Standards, Section B} \textbf{69B} (1965), 125--130.

\bibitem{EJ}
J.~Edmonds and E.~L.~Johnson.
\href{https://doi.org/10.1007/BF01580113}{Matching, Euler tours and the Chinese postman.}
\emph{Mathematical Programming} \textbf{5} (1973), 88--124.

\bibitem{FRS}
U.~Feige, R.~Ravi and M.~Singh.
\href{https://doi.org/10.1007/978-3-319-07557-0_23}{Short tours through large linear forests.}
In \emph{Proceedings of IPCO 2014}, Lecture Notes in Computer Science \textbf{8494} (2014), 273--284.

\bibitem{Goe}
M.~X.~Goemans.
\href{https://doi.org/10.1007/BF01585563}{Worst-case comparison of valid inequalities for the TSP.}
\emph{Mathematical Programming} \textbf{69} (1995), 335--349.

\bibitem{GB}
M.~X.~Goemans and D.~J.~Bertsimas.
\href{https://doi.org/10.1007/BF01580607}{Survivable networks, linear programming relaxations and the parsimonious property.}
\emph{Mathematical Programming} \textbf{60} (1993), 145--166.

\bibitem{GST}
S.~Gupta, M.~Sohrabi and L.~Tun\c{c}el.
Approximating graphic TSP by $b$-matchings.
\arx{2611.13585v2}, 2026.

\bibitem{HK}
M.~Held and R.~M.~Karp.
\href{https://doi.org/10.1287/opre.18.6.1138}{The traveling-salesman problem and minimum spanning trees.}
\emph{Operations Research} \textbf{18} (1970), 1138--1162.

\bibitem{KKO}
A.~R.~Karlin, N.~Klein and S.~Oveis Gharan.
\href{https://doi.org/10.1287/opre.2022.2338}{A (slightly) improved approximation algorithm for metric TSP.}
\emph{Operations Research} \textbf{72} (2024), 2543--2594.
Preliminary version in \emph{Proceedings of STOC 2021}, 32--45.

\bibitem{KKOgap}
A.~R.~Karlin, N.~Klein and S.~Oveis Gharan.
\href{https://doi.org/10.1109/FOCS54457.2022.00084}{A (slightly) improved bound on the integrality gap of the subtour LP for TSP.}
In \emph{Proceedings of FOCS 2022}, 832--843.

\bibitem{MS}
T.~M\"omke and O.~Svensson.
\href{https://doi.org/10.1145/2739008}{Removing and adding edges for the traveling salesman problem.}
\emph{Journal of the ACM} \textbf{63} (2016), no.~1, article 2.
Preliminary version as \emph{Approximating graphic TSP by matchings}, in \emph{Proceedings of FOCS 2011}, 560--569.

\bibitem{Mucha}
M.~Mucha.
\href{https://doi.org/10.4230/LIPIcs.STACS.2012.30}{$13/9$-approximation for graphic TSP.}
In \emph{Proceedings of STACS 2012}, LIPIcs \textbf{14} (2012), 30--41.

\bibitem{Newman}
A.~Newman.
\href{https://doi.org/10.1137/19M1259353}{An improved analysis of the M\"omke--Svensson algorithm for graph-TSP on subquartic graphs.}
\emph{SIAM Journal on Discrete Mathematics} \textbf{34} (2020), 865--884.
See also \arx{1407.2524v4}.

\bibitem{OGSS}
S.~Oveis Gharan, A.~Saberi and M.~Singh.
\href{https://doi.org/10.1109/FOCS.2011.80}{A randomized rounding approach to the traveling salesman problem.}
In \emph{Proceedings of FOCS 2011}, 550--559.

\bibitem{SV}
A.~Seb\H{o} and J.~Vygen.
\href{https://doi.org/10.1007/s00493-014-2960-3}{Shorter tours by nicer ears: $7/5$-approximation for the graph-TSP, $3/2$ for the path version, and $4/3$ for two-edge-connected subgraphs.}
\emph{Combinatorica} \textbf{34} (2014), 597--629.

\bibitem{Ser}
A.~I.~Serdyukov.
\href{https://www.mathnet.ru/eng/da1078}{Some extremal bypasses in graphs} (in Russian).
\emph{Upravliaemie Sistemy} \textbf{17} (1978), 76--79.

\bibitem{Tutte}
W.~T.~Tutte.
\href{https://doi.org/10.4153/CJM-1954-033-3}{A short proof of the factor theorem for finite graphs.}
\emph{Canadian Journal of Mathematics} \textbf{6} (1954), 347--352.

\bibitem{WYY}
M.~C.~Wigal, Y.~Yoo and X.~Yu.
\href{https://doi.org/10.1016/j.jctb.2022.09.002}{Approximating TSP walks in subcubic graphs.}
\emph{Journal of Combinatorial Theory, Series B} \textbf{158} (2023), 70--104.
Corrected version, \arx{2112.06278v2}, 2026.

\bibitem{Wol}
L.~A.~Wolsey.
\href{https://doi.org/10.1007/BFb0120913}{Heuristic analysis, linear programming and branch and bound.}
\emph{Mathematical Programming Study} \textbf{13} (1980), 121--134.

\end{thebibliography}
\end{document}